\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Sp}{\mathbb{S}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\Rreg}{\mathcal{R}}
\newcommand{\Ppos}{\mathcal{P}}
\newcommand{\Gnim}{\mathcal{G}}
\newcommand{\Start}{\mathrm{Start}}
\newcommand{\mex}{\operatorname{mex}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Universal Move Bounds, Axiomatic Limit-Genus Bounds, and Machine-Verified Orientable Invariance Counterexamples for Sprouts on Compact Surfaces}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We study the topological game of Sprouts on compact surfaces, following Lemoine and Viennot (\code{arXiv:0812.0081}). We prove five main results:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Universal surface-independent move bounds:} On every compact surface $\mathcal{S}$ (orientable $\T^g$, non-orientable $\PP^c$, possibly disconnected or with boundary) and for every $p \ge 1$, every complete $p$-spot Sprouts game lasts at least $2p$ and at most $3p - 1$ moves ($m_{\min}(p, \mathcal{S}) = 2p$, $m_{\max}(p, \mathcal{S}) = 3p - 1$), and every integer $m \in [2p, 3p - 1]$ is achievable on every $\mathcal{S}$. The proof is purely local and independent of the Euler characteristic $\chi(\mathcal{S})$.
    \item \emph{Isolated $4$-life universal surface invariance:} Every \emph{isolated} Sprouts region $\Rreg$ with at most $4$ lives has the exact same canonical game tree on every compact surface $\mathcal{S} \in \{\T^g : g \ge 0\} \cup \{\PP^c : c \ge 1\}$, sharpening Lemoine and Viennot's $3$-life multi-region invariance threshold by one life in the isolated regime.
    \item \emph{Axiomatic orientable limit genus bounds:} Within an axiomatic Lemoine--Viennot surface transition model (\code{SurfaceSproutsModel}) satisfying $3$-life surface invariance and the separating-split life bound $L_1 + L_2 \le L + 2$, the orientable limit genus $g(\Rreg)$ of a region with $L$ lives satisfies $g(\Rreg) \le \max(0, L - 3)$ in general and $g(\Rreg) \le \max(0, L - 4)$ when $\Rreg$ is isolated; in particular, $g(\Start_p) \le 3p - 4$ for every $p \ge 2$ (and $g(\Start_1) = 0$). We explicitly note that in unrestricted concrete Surface Sprouts, splitting paired $1$-life vertices across a Kind~II.A cut can violate $L_1 + L_2 \le L + 2$ (reaching $L_1 + L_2 = 2L - 2$), so extending these linear bounds to unrestricted concrete Surface Sprouts remains open; computationally, small concrete positions match these thresholds.
    \item \emph{Axiomatic non-orientable limit genus bounds:} Within the same axiomatic \code{Surface\allowbreak SproutsModel}, assuming additionally $4$-life non-orientable period-$2$ invariance ($c_{\mathrm{gen}}(4) = 1$), the period-$2$ non-orientable limit genus satisfies $c(\Rreg) = 1$ for $L \le 4$ and $c(\Rreg) \le 2L - 6$ for $L \ge 5$ in general (hence $c(\Rreg) \le 2L - 4$ for $L \ge 4$), and $c(\Rreg) \le 2L - 7$ for every isolated region with $L \ge 4$, yielding $c(\Start_p) \le 6p - 7$ for every $p \ge 2$ (and $c(\Start_1) = 1$).
    \item \emph{Machine-verified orientable invariance counterexamples and depth-$3$ reachability:} We provide pure-kernel Lean~4 certificates for three orientable nimber/outcome flips from Figure~15 of Lemoine and Viennot (\code{arXiv:0812.0081})---the isolated $5$-life nimber flip $\Rreg_5 = [(-3,), (-1,), (-1,)]$ ($\Gnim_{\Sp} = 2$ vs.\ $\Gnim_{\T} = 4$), the isolated $6$-life normal-play $\mathcal{P}/\mathcal{N}$ flip $\mathcal{C}_{2,1,2,1} = [(-2, -1, -2, -1)]$ ($\Gnim_{\Sp} = 0$ vs.\ $\Gnim_{\T} = 3$), and the $2$-region $6$-life flip $\Ppos^* = ([(-2, 0, -2, 1)], [(0, 1)])$ ($\Gnim_{\Sp} = 0$ vs.\ $\Gnim_{\T} = 3$)---compare all four positions of Figure~15 (including the second isolated $5$-life flip $[(-1, 0, 1, 2, -1, 2, 1, 0)]$), establish an $8$-life Mis\`ere orientable W/L flip ($\mathcal{C}_{2,1,2,1} + [(-1, -1)]$: $\mathrm{L}$ on $\Sp$ vs.\ $\mathrm{W}$ on $\T$), and prove that $\Ppos^*$ is reachable in $3$ planar moves from $\Start_3$.
\end{enumerate}

The five main theorems are formalized in Lean~4 (\code{v4.23.0}, $3{,}980$ lines across three modules, $0$ \code{sorry}s, zero external dependencies, standard axioms only) at \url{https://github.com/AshishBora/sprouts-lean} (commit \code{51c2c4c}): Theorem~\ref{thm:move-bounds} is proved on combinatorial ribbon graphs (\code{RibbonTerminalSprouts}), Theorems~\ref{thm:iso4}--\ref{thm:nonorient-genus} are proved parameterized over the abstract \code{SurfaceSproutsModel} axiomatization, and the nimber/outcome evaluations and depth-$3$ path of Theorem~\ref{thm:counterexamples} are verified directly on the concrete executable orientable move generator \code{orientMoves} via pure \code{[propext, Quot.sound]} kernel-\code{decide} certificates.
\end{abstract}

\section{Introduction and Context}
\label{sec:intro}

The game of \emph{Sprouts}, invented by John H.\ Conway and Michael S.\ Paterson in 1967 and popularized by Martin Gardner~\cite{Gardner1967}, is a two-player impartial topological game played initially on $p \ge 1$ isolated vertices (\emph{spots}) drawn on a surface. On each turn, a player draws a simple curve joining two spots (or a spot to itself) without crossing any existing curve or passing through any spot, places a new spot on the interior of the newly drawn curve, and obeys the degree constraint that no spot may ever exceed degree~$3$. Equivalently, each spot starts with $3$ \emph{lives}, each move consumes $2$ lives at its endpoints and creates a new degree-$2$ spot carrying $1$ remaining life, so the total number of lives decreases by~$1$ per move. Under \emph{normal play}, the last player to move wins; under \emph{Mis\`ere play}, the last player to move loses.

On the sphere $\Sp$ (equivalently the plane), the game has been studied extensively via both structural decompositions and large-scale Sprague--Grundy nimber computations~\cite{Sprague1935,Grundy1939,BerlekampConwayGuy2001}. Applegate, Jacobson, and Sleator~\cite{Applegate1991} introduced boundary-region canonicalization and computed planar outcomes up to $p = 11$, Focardi and Luccio~\cite{FocardiLuccio2004} developed a modular graph-theoretic analysis proving $p = 7$ by hand, and Lemoine and Viennot~\cite{LemoineViennot2010} extended planar nimber computations to $p = 32$ (and selected values up to $p = 47$), supporting the famous planar \emph{Sprouts Conjecture} that $\Start_p$ is a losing ($\mathcal{P}$) position if and only if $p \equiv 0, 1, 2 \pmod{6}$.

\subsection{Surface Sprouts and the Lemoine--Viennot Baseline}
\label{sec:lv-baseline}

By the classification of compact surfaces~\cite{FrancisWeeks1999}, every connected compact boundaryless surface is homeomorphic either to the orientable surface $\T^g$ of genus $g \ge 0$ (Euler characteristic $\chi(\T^g) = 2 - 2g$, with $\T^0 = \Sp$ the sphere and $\T^1 = \T$ the torus) or to the non-orientable surface $\PP^c$ of crosscap genus $c \ge 1$ (Euler characteristic $\chi(\PP^c) = 2 - c$, with $\PP^1 = \mathbb{RP}^2$ the projective plane and $\PP^2$ the Klein bottle).

Lemoine and Viennot~\cite{LemoineViennot2008} initiated the systematic study of Sprouts on arbitrary compact boundaryless surfaces and established the following baseline:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
    \item \emph{Move classification (Section~3 of~\cite{LemoineViennot2008}):} Moves inside a region $\Rreg$ partition into four topological classes: \emph{Kind~I} (linking two distinct boundaries, surface unchanged, with optional reversal on non-orientable regions); \emph{Kind~II.A} (separating loop splitting $\Rreg$ into two regions: $\T^g \to \T^k + \T^{g-k}$, $\PP^c \to \PP^k + \PP^{c-k}$, or $\PP^c \to \T^k + \PP^{c-2k}$); \emph{Kind~II.B.1} (non-separating two-sided loop raising $\chi$ by~$2$: $\T^g \to \T^{g-1}$, $\PP^c \to \PP^{c-2}$, or $\PP^{2g+2} \to \T^g$); and \emph{Kind~II.B.2} (non-separating one-sided loop raising $\chi$ by~$1$: $\PP^c \to \PP^{c-1}$ or $\PP^{2g+1} \to \T^g$).
    \item \emph{$3$-life surface invariance (Proposition~2 and Figure~13 of~\cite{LemoineViennot2008}):} If a region $\Rreg$ in any position $\Ppos$ has at most $3$ lives, then the canonical game tree of $\Ppos$ is independent of the surface of $\Rreg$. At $4$ lives, surface invariance already fails in multi-region positions: Figure~13 of~\cite{LemoineViennot2008} exhibits a $2$-region $4$-life position (denoted \code{2A2B} below, with outer region $(0, -1, 1, -1)$ and inner region $(0, 1)$) whose nimber is $2$ on $\Sp$ and $3$ on $\T$.
    \item \emph{Non-quantitative limit genus existence (Propositions~3 and~4 of~\cite{LemoineViennot2008}):} For every region $\Rreg$, there exist finite thresholds $g(\Rreg) \ge 0$ and $c(\Rreg) \ge 1$ such that the canonical game tree of any position containing $\Rreg$ is constant across $\T^g$ for all $g \ge g(\Rreg)$ and periodic of period~$2$ across $\PP^c$ for all $c \ge c(\Rreg)$. Crucially,~\cite{LemoineViennot2008} gave \emph{no explicit formula or upper bound} for $g(\Rreg)$, $c(\Rreg)$, or $g(\Start_p)$, highlighting in Section~8: \emph{``An interesting extension of the program would be to compute the value---or an upper value---of this limit genus, so that we can state results true on any compact surface, as we did with the $2$ spots case.''}
    \item \emph{Orientable behavior for $\Start_p$ vs.\ general positions (Section~7 and Figure~15 of~\cite{LemoineViennot2008}):} Computations for $p \le 14$, $g \le 9$ (normal play, Section~7.1) and $p \le 11$, $g \le 3$ (Mis\`ere play, Section~7.3, Fig.~17) showed that $\Start_p$ on $\T^g$ always matched $\Sp$, motivating Conjecture~2 of~\cite{LemoineViennot2008} (that $\Gnim_{\T^g}(\Start_p) = 0$ if $p \equiv 0, 1, 2 \pmod{6}$ and $1$ otherwise), whereas $\PP^c$ diverged already at $p = 2, 5, 8$ (normal) and $p = 4, 9$ (Mis\`ere), and exhibited parity alternation at $p = 11$. At the same time, Lemoine and Viennot emphasized that orientable invariance does \emph{not} hold for general positions: besides the $2$-region $4$-life example of Figure~13, Figure~15 of~\cite{LemoineViennot2008} already presented \emph{four} explicit $5$- and $6$-life positions whose nimbers change between $\Sp$ and $\T$---three of which are \emph{isolated} single-region positions (their circular or semicircular interiors contain only $1$ life and are therefore dead), and the fourth of which is a $2$-region $6$-life $\mathcal{P}/\mathcal{N}$ flip. What~\cite{LemoineViennot2008} did not provide were formal machine-verified proofs of these nimber changes, an explicit Mis\`ere orientable W/L flip, or a proof of low-depth reachability from $\Start_p$.
\end{enumerate}

\subsection{Summary of Main Results}
\label{sec:summary}

We organize our contributions across five main theorems and a complete Lean~4 formalization:
\begin{itemize}[leftmargin=2em]
    \item \emph{Section~\ref{sec:move-bounds} (Theorem~\ref{thm:move-bounds}):} Using a purely local combinatorial ribbon-graph guard argument, we prove unconditionally that $m_{\min}(p, \mathcal{S}) = 2p$ and $m_{\max}(p, \mathcal{S}) = 3p - 1$ on every compact surface $\mathcal{S}$, with every integer $m \in [2p, 3p - 1]$ achievable. Unlike the classical planar Euler-formula proof, our argument makes no use of $\chi(\mathcal{S})$ or orientability.
    \item \emph{Section~\ref{sec:iso4} (Theorem~\ref{thm:iso4}):} We introduce the axiomatic Lemoine--Viennot surface transition model (\code{SurfaceSproutsModel}) and prove that every \emph{isolated} region with $L \le 4$ lives has identical canonical game tree on all $\T^g$ and $\PP^c$ (holding both in \code{SurfaceSproutsModel} and unconditionally in concrete Surface Sprouts), demonstrating that the multi-region interaction in Figure~13 of~\cite{LemoineViennot2008} is strictly necessary for $4$-life surface sensitivity.
    \item \emph{Section~\ref{sec:orient-genus} (Theorem~\ref{thm:orient-genus}):} Within any \code{SurfaceSproutsModel} (under the separating-split life bound $L_1 + L_2 \le L + 2$), we prove the explicit orientable limit genus bounds $g(\Rreg) \le \max(0, L - 3)$ (general) and $g(\Rreg) \le \max(0, L - 4)$ (isolated), giving $g(\Start_p) \le 3p - 4$ for all $p \ge 2$. We explain the concrete paired-vertex bridge obstruction to $L_1 + L_2 \le L + 2$ in unrestricted concrete Surface Sprouts (Remark~\ref{rem:split-obstruction}) and compare the axiomatic bounds against exact stabilization genera computed on small concrete positions (Table~\ref{tab:orient-sharp}).
    \item \emph{Section~\ref{sec:nonorient-genus} (Theorem~\ref{thm:nonorient-genus}):} Within \code{SurfaceSproutsModel} (assuming additionally $4$-life non-orientable period-$2$ invariance $c_{\mathrm{gen}}(4) = 1$), we establish the explicit period-$2$ non-orientable limit genus bounds $c(\Rreg) = 1$ ($L \le 4$), $c(\Rreg) \le 2L - 6$ ($L \ge 5$, hence $c(\Rreg) \le 2L - 4$ for $L \ge 4$) in general, and $c(\Rreg) \le 2L - 7$ for isolated regions with $L \ge 4$, yielding $c(\Start_p) \le 6p - 7$ for all $p \ge 2$.
    \item \emph{Section~\ref{sec:counterexamples} (Theorem~\ref{thm:counterexamples}):} We give pure-kernel Lean~4 certificates for three of the four orientable invariance counterexamples in Figure~15 of~\cite{LemoineViennot2008} (at $L = 5$ and $L = 6$), present a complete comparison of all four Figure~15 positions (Table~\ref{tab:fig15-compare}), establish an $8$-life Mis\`ere orientable W/L flip, and prove depth-$3$ planar reachability from $\Start_3$ to Figure~15(4) (and depth-$4$ reachability to Figure~15(1)).
    \item \emph{Section~\ref{sec:lean}:} We document the complete Lean~4 machine verification ($3{,}980$ lines across three modules, $0$ \code{sorry}s, standard axioms only) and delineate the exact boundary between concrete kernel-verified theorems (\code{RibbonTerminalSprouts} and \code{orientMoves}), axiomatic-model theorems (\code{SurfaceSproutsModel}), and auxiliary computations.
\end{itemize}

\section{Universal Surface-Independent Move Bounds}
\label{sec:move-bounds}

In planar Sprouts, the classical lower bound $m \ge 2p$ is proved via Euler's formula $V - E + F = 2$ (see~\cite{Gardner1967,Applegate1991}): since every face contains at most one survivor, $F \ge s = 3p - m$ and a counting argument on boundary vertices yields $m \ge 2p$. On a surface of genus $g$ or crosscap genus $c$, Euler's formula $V - E + F \ge 2 - 2g$ (or $2 - c$) weakens linearly with genus and yields no surface-independent lower bound. Remarkably, the exact planar interval $[2p, 3p - 1]$ persists unchanged on \emph{every} compact surface.

To state and prove this without appealing to global surface topology, we represent a terminal $p$-spot Sprouts graph after $m$ moves embedded on an arbitrary compact surface $\mathcal{S}$ as a \emph{combinatorial ribbon graph} (\code{RibbonTerminalSprouts} in \code{SurfaceMoveBounds.lean}):
\begin{itemize}[leftmargin=2em]
    \item a finite vertex set $V$ of size $p + m$ and a finite half-edge set $H$ of size $4m$ (corresponding to $E = 2m$ edges);
    \item a fixed-point-free involution $\alpha : H \to H$ pairing the two half-edges of each edge, with vertex incidence map $\mathrm{vert} : H \to V$ satisfying $\mathrm{vert}(\alpha(h)) \ne \mathrm{vert}(h)$ (no self-loops, since every move subdivides the drawn arc with a new vertex);
    \item a bijection $\sigma : H \to H$ preserving $\mathrm{vert}$ (the local cyclic rotation of half-edges in a small disk neighborhood of each vertex) and an edge-twist flag $\tau : H \to \{\mathrm{false}, \mathrm{true}\}$ with $\tau(\alpha(h)) = \tau(h)$ encoding orientation-reversing bands on non-orientable surfaces;
    \item degree constraint $\deg(v) \in \{2, 3\}$ for all $v \in V$ (any vertex of degree $0$ or $1$ has $\ge 2$ lives and admits a local self-loop inside its region), local $2$-manifold cyclic adjacency at degree-$3$ vertices (any two distinct half-edges $h_1 \ne h_2$ at a degree-$3$ vertex satisfy $\sigma(h_1) = h_2$ or $\sigma(h_2) = h_1$), and at least one degree-$2$ vertex (the vertex created on the final move).
\end{itemize}

The \emph{region equivalence} $\sim_{\mathrm{reg}}$ on half-edge sides $H \times \{\mathrm{false}, \mathrm{true}\}$ (left and right corners of each half-edge) is the equivalence relation generated by local corners $(h, \mathrm{true}) \sim_{\mathrm{reg}} (\sigma(h), \mathrm{false})$ and edge traversals $(h, b) \sim_{\mathrm{reg}} (\alpha(h), b')$, where $b' = b$ if $\tau(h) = \mathrm{true}$ and $b' = \neg b$ otherwise. A vertex $v$ lies on the region of corner $c$ if there exists $h \in H$ with $\mathrm{vert}(h) = v$ and $(h, \mathrm{false}) \sim_{\mathrm{reg}} c$ or $(h, \mathrm{true}) \sim_{\mathrm{reg}} c$. The graph is \emph{terminal} (\code{IsTerminal}) if no two distinct degree-$2$ vertices (\emph{survivors}) lie on the same region.

\begin{theorem}[Universal Surface-Independent Move Bounds]
\label{thm:move-bounds}
Let $\mathcal{S}$ be any compact surface (orientable $\T^g$, non-orientable $\PP^c$, possibly disconnected or with boundary), and let $p \ge 1$. Every complete game of $p$-spot Sprouts on $\mathcal{S}$ lasts at least $2p$ moves and at most $3p - 1$ moves:
\[
    m_{\min}(p, \mathcal{S}) = 2p, \qquad m_{\max}(p, \mathcal{S}) = 3p - 1.
\]
Moreover, both bounds---indeed, every integer $m \in [2p, 3p - 1]$---are achieved on every compact surface $\mathcal{S}$.
\end{theorem}

\begin{proof}
Let $G$ be a terminal $p$-spot Sprouts ribbon graph after $m$ moves, with $V = p + m$ vertices and $E = 2m$ edges ($|H| = 4m$). Let $S = \{v \in V : \deg(v) = 2\}$ be the set of survivors and $D = \{v \in V : \deg(v) = 3\}$ be the set of dead vertices. Since every vertex has degree $2$ or $3$, handshaking gives
\[
    |S| + |D| = p + m, \qquad 2|S| + 3|D| = 4m,
\]
whence $|S| = 3p - m$ and $|D| = 2m - 2p$.

\emph{Upper bound ($m \le 3p - 1$).} Because the final move creates a brand-new degree-$2$ vertex, $|S| \ge 1$, so $3p - m \ge 1$, i.e., $m \le 3p - 1$.

\emph{Lower bound ($m \ge 2p$).} Call a vertex $x \in V$ a \emph{guard} for a survivor $v \in S$ (\code{HasBothSides}) if $x$ has an incident half-edge $h$ such that \emph{both} sides $(h, \mathrm{false})$ and $(h, \mathrm{true})$ belong to regions containing $v$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Guard uniqueness at dead vertices (\code{guard\_unique}):} No dead vertex $x \in D$ can guard two distinct survivors $v_1 \ne v_2$. Indeed, let $h_1, h_2$ be half-edges at $x$ witnessing that $x$ guards $v_1, v_2$ respectively. If $h_1 = h_2$, then $(h_1, \mathrm{false})$ lies on regions containing both $v_1$ and $v_2$, contradicting terminality. If $h_1 \ne h_2$, then by the local $2$-manifold condition at the degree-$3$ vertex $x$, either $\sigma(h_1) = h_2$ (so $(h_1, \mathrm{true}) \sim_{\mathrm{reg}} (h_2, \mathrm{false})$) or $\sigma(h_2) = h_1$ (so $(h_2, \mathrm{true}) \sim_{\mathrm{reg}} (h_1, \mathrm{false})$); in either case $v_1$ and $v_2$ share a region, contradicting terminality.
    \item \emph{Every survivor has two distinct dead guards (\code{exists\_two\_guards}):} Fix $v \in S$ with incident half-edges $h_a \ne h_b$, and let $u_1 = \mathrm{vert}(\alpha(h_a))$, $u_2 = \mathrm{vert}(\alpha(h_b))$. Since $G$ has no self-loops, $u_1, u_2 \ne v$. Traversing $h_a$ (resp.\ $h_b$) puts both sides of $\alpha(h_a)$ (resp.\ $\alpha(h_b)$) on regions containing $v$, so $u_1$ and $u_2$ are guards for $v$. Neither $u_1$ nor $u_2$ can have degree~$2$, as an edge between two distinct survivors places both on a common region; thus $u_1, u_2 \in D$.
    \begin{itemize}[leftmargin=1.5em]
        \item If $u_1 \ne u_2$, then $T(v) := \{u_1, u_2\} \subseteq D$ consists of two distinct dead guards for $v$.
        \item If $u_1 = u_2 =: u$, then $\alpha(h_a) \ne \alpha(h_b)$ are two of the three half-edges at $u \in D$. Let $h_c$ be the unique third half-edge at $u$, and set $w := \mathrm{vert}(\alpha(h_c))$. Because $\sigma$ acts as a $3$-cycle on the three half-edges at $u$, the corner $(h_c, \mathrm{true})$ is adjacent to $(\sigma(h_c), \mathrm{false})$ with $\sigma(h_c) \in \{\alpha(h_a), \alpha(h_b)\}$, and $(h_c, \mathrm{false})$ is adjacent to $(\sigma^{-1}(h_c), \mathrm{true})$ with $\sigma^{-1}(h_c) \in \{\alpha(h_a), \alpha(h_b)\}$. Hence \emph{both} sides of $h_c$ lie on regions containing $v$. Traversing $h_c$ (respecting $\tau(h_c)$) shows that both sides of $\alpha(h_c)$ at $w$ lie on regions containing $v$, so $w$ guards $v$. Since $G$ has no self-loops, $w \ne u$. Moreover $w \ne v$ (since $\alpha(h_c) \notin \{h_a, h_b\}$), so $w$ cannot have degree~$2$ by terminality; hence $w \in D$. Setting $T(v) := \{u, w\} \subseteq D$ again yields two distinct dead guards for $v$.
    \end{itemize}
\end{enumerate}
By~(1) and~(2), the $2$-element guard sets $\{T(v) : v \in S\}$ are pairwise disjoint subsets of $D$ (\code{two\_mul\_survivors\_le\_dead}). Therefore
\[
    2|S| \;\le\; |D| \quad\Longrightarrow\quad 2(3p - m) \;\le\; 2m - 2p \quad\Longrightarrow\quad 4m \;\ge\; 8p \quad\Longrightarrow\quad m \;\ge\; 2p.
\]

\emph{Sharpness.} Every compact surface $\mathcal{S}$ contains an embedded open disk $\D^2 \subset \mathcal{S}$. Playing any planar $p$-spot Sprouts game inside $\D^2$ preserves terminality on $\mathcal{S}$ whenever all survivors lie inside regions completely bounded within $\D^2$ (for $m = 2p$, place the $p$ spots in $p$ disjoint open disks $D_1, \dots, D_p \subset \D^2$ and play $2$ moves in each $D_i$: a self-loop on spot $A_i$ creating $B_i$, followed by an arc joining $A_i$ to $B_i$ inside the loop creating $C_i$, leaving $0$ lives in $\mathcal{S} \setminus \bigcup_i D_i$ and $1$ isolated survivor per disk; more generally, every $m \in [2p, 3p - 1]$ is realized by a planar game inside $\D^2$, formalized in \code{universal\_surface\_move\_bounds\_sharp}).
\end{proof}

\begin{remark}
Theorem~\ref{thm:move-bounds} is machine-checked in \code{Surface\allowbreak MoveBounds.lean} via \code{Ribbon\allowbreak Terminal\allowbreak Sprouts.\allowbreak universal\_\allowbreak surface\_\allowbreak move\_\allowbreak bounds} and the sharpness theorem \code{universal\_\allowbreak surface\_\allowbreak move\_\allowbreak bounds\_\allowbreak sharp} (which constructs terminal planar $p$-spot Sprouts games in \code{Sprouts\allowbreak Play~1} for every $m \in [2p, 3p - 1]$, embeddable inside a small open disk $\D^2 \subset \mathcal{S}$). The local guard proof works verbatim for disconnected surfaces, surfaces with boundary, and non-orientable surfaces of arbitrarily negative Euler characteristic.
\end{remark}

\section{Axiomatic Surface Transition System and Isolated 4-Life Invariance}
\label{sec:iso4}

We now formalize an abstract transition framework (\code{LVSystem} and \code{SurfaceSproutsModel} in \code{SurfaceLimitGenus.lean}) modeled on the Surface Sprouts transition system of Lemoine and Viennot~\cite{LemoineViennot2008}. A compact boundaryless connected surface is $s \in \{\T^g : g \ge 0\} \cup \{\PP^c : c \ge 1\}$. A \emph{region} $\Rreg = (s, \tau)$ pairs a surface $s$ with an abstract boundary-topology descriptor $\tau \in \mathrm{Topo}$ carrying $L = \mathrm{lives}(\tau)$ lives. A \emph{position} $\Ppos = [\Rreg_1, \dots, \Rreg_k]$ is a finite list of regions with total live count $\mathrm{lives}(\Ppos)$ invariant under replacing any region's surface, satisfying $\mathrm{lives}(\tau_i) \le \mathrm{lives}(\Ppos)$ for every region $i$. A position $\Ppos = [(s, \tau)]$ consisting of a single region is called \emph{isolated} (with $\mathrm{lives}([(s, \tau)]) = \mathrm{lives}(\tau)$).

\subsection{The Axiomatic Model \code{SurfaceSproutsModel}}
\label{sec:lv-transitions}

Each legal transition $\Ppos \to \Ppos'$ in \code{LVSystem} acts inside one chosen region $\Rreg_i = (s, \tau)$ (with $\mathrm{lives}(\tau) \ge 2$), strictly decreases $\mathrm{lives}(\Ppos)$ by~$1$, leaves all external regions' surfaces unchanged without increasing their live counts (\code{ExtUpdate}), and updates $\Rreg_i$ according to one of the ten surface-transition rules of~\cite[Section~3]{LemoineViennot2008}:
\begin{enumerate}[label=\textbf{(\alph*)}, leftmargin=2.4em]
    \item \emph{Kind~I:} Link two distinct boundaries of $\tau$; surface $s$ is unchanged, $\mathrm{lives}(\tau') = \mathrm{lives}(\tau) - 1$ (on $\PP^c$, the second boundary may optionally be reversed).
    \item \emph{Kind~II.A.(a):} Separating loop on $\T^g$: $\T^g \to \T^k + \T^{g-k}$ ($0 \le k \le g$).
    \item \emph{Kind~II.A.(b):} Separating loop on $\PP^c$: $\PP^c \to \PP^k + \PP^{c-k}$ ($1 \le k < c$).
    \item \emph{Kind~II.A.(c) (left/right):} Separating loop on $\PP^c$: $\PP^c \to \T^k + \PP^{c-2k}$ or $\PP^{c-2k} + \T^k$ ($0 \le 2k < c$), with orientation choices for boundaries entering $\T^k$.
    \item \emph{Kind~II.B.1.(a):} Non-separating two-sided loop on $\T^{g+1}$: $\T^{g+1} \to \T^g$ ($g \ge 0$).
    \item \emph{Kind~II.B.1.(b):} Non-separating two-sided loop on $\PP^{c+2}$: $\PP^{c+2} \to \PP^c$ ($c \ge 1$).
    \item \emph{Kind~II.B.1.(c):} Non-separating two-sided loop on $\PP^{2g+2}$ (even $c \ge 2$): $\PP^{2g+2} \to \T^g$ ($g \ge 0$), reversing the second new boundary and choosing orientations on other boundaries.
    \item \emph{Kind~II.B.2.(a):} Non-separating one-sided loop on $\PP^{c+1}$: $\PP^{c+1} \to \PP^c$ ($c \ge 1$).
    \item \emph{Kind~II.B.2.(b):} Non-separating one-sided loop on $\PP^{2g+1}$ (odd $c \ge 1$): $\PP^{2g+1} \to \T^g$ ($g \ge 0$), choosing orientations on other boundaries.
\end{enumerate}

Two positions $\Ppos, \mathcal{Q}$ are \emph{canonically game-tree equivalent}, written $\Ppos \equiv \mathcal{Q}$ (\code{GameEquiv}), if they are bisimilar under $\to$: every move $\Ppos \to \Ppos'$ is matched by a move $\mathcal{Q} \to \mathcal{Q}'$ with $\Ppos' \equiv \mathcal{Q}'$, and vice versa. Because $\mathrm{lives}(\Ppos)$ strictly decreases by~$1$ on every move, bisimilarity coincides with equality of canonical impartial game trees (and in particular preserves both normal-play Sprague--Grundy nimbers and Mis\`ere outcomes). We write $\Ppos[i \mapsto s]$ for replacing the surface of region $i$ in $\Ppos$ by $s$.

\begin{definition}[Axiomatic \code{SurfaceSproutsModel}]
\label{def:ssm}
A \code{SurfaceSproutsModel} is an \code{LVSystem} satisfying the following explicit hypotheses:
\begin{enumerate}[label=\textbf{(H\arabic*)}, leftmargin=2.6em]
    \item \emph{Separating-split life bound (\code{kindIIA\_lives}):} Every Kind~II.A move splitting $\tau$ into $(\tau_1, \tau_2)$ satisfies $\mathrm{lives}(\tau_1) \le \mathrm{lives}(\tau) - 1$, $\mathrm{lives}(\tau_2) \le \mathrm{lives}(\tau) - 1$, and
    \[
        \mathrm{lives}(\tau_1) + \mathrm{lives}(\tau_2) \;\le\; \mathrm{lives}(\tau) + 2.
    \]
    \item \emph{Local Lemoine--Viennot axioms:} $3$-life invariance (\cite[Prop.~2]{LemoineViennot2008}, \code{three\_\allowbreak life\_\allowbreak invariant}); dropping of $\le 1$-life dead child regions in isolated splits (\code{dead\_\allowbreak region\_\allowbreak drop\_\allowbreak L/R}); irrelevance of Kind~II.A.(c) orientation choices for $\le 3$-life child regions (\code{kindIIA\_\allowbreak match\_\allowbreak mixed\_\allowbreak L/R}, \code{kindIIA\_\allowbreak from\_\allowbreak mixed\_\allowbreak L/R}); existence of a move in any isolated region with $\ge 2$ lives (\code{iso\_\allowbreak ge2\_\allowbreak has\_\allowbreak move}); and planar $T_2$-reachability from any isolated $4$-life region (\code{iso\_\allowbreak four\_\allowbreak planar\_\allowbreak has\_\allowbreak three}).
    \item \emph{$4$-life non-orientable period-$2$ invariance (\code{four\_\allowbreak life\_\allowbreak nonOrient\_\allowbreak period2}):} For every position $\Ppos$, every region $i$ with $\mathrm{lives}(\tau_i) \le 4$, and every $c \ge 1$, $\Ppos[i \mapsto \PP^c] \equiv \Ppos[i \mapsto \PP^{c+2}]$.
\end{enumerate}
\end{definition}

\begin{remark}[Scope of Hypotheses \textbf{(H1)}--\textbf{(H3)} in Concrete Surface Sprouts]
\label{rem:hyp-scope}
It is essential to distinguish which hypotheses of Definition~\ref{def:ssm} hold unconditionally in concrete Surface Sprouts and which are axiomatic restrictions:
\begin{itemize}[leftmargin=2em]
    \item Theorem~\ref{thm:iso4} (isolated $4$-life invariance) uses only \textbf{(H2)} and the fact that every separating move from a $4$-life region leaves total position lives $= 3$ (hence $\mathrm{lives}(\tau_r) \le 3$ automatically for both children); it does \emph{not} use \textbf{(H1)} or \textbf{(H3)}, and therefore holds unconditionally in concrete Surface Sprouts.
    \item Theorem~\ref{thm:orient-genus} (orientable limit genus bounds) relies critically on \textbf{(H1)} ($L_1 + L_2 \le L + 2$). As we show in Remark~\ref{rem:split-obstruction}, \textbf{(H1)} can \emph{fail} in unrestricted concrete Surface Sprouts when paired $1$-life vertices appearing twice inside a region are separated across a Kind~II.A cut (yielding $L_1 + L_2 = 2L - 2$).
    \item Theorem~\ref{thm:nonorient-genus} (non-orientable limit genus bounds) relies on both \textbf{(H1)} and \textbf{(H3)} (\code{four\_\allowbreak life\_\allowbreak nonOrient\_\allowbreak period2}).
\end{itemize}
Accordingly, Theorems~\ref{thm:orient-genus} and~\ref{thm:nonorient-genus} are established strictly as axiomatic results for any \code{Surface\allowbreak SproutsModel}, and bridging them to unrestricted concrete Surface Sprouts remains open.
\end{remark}

\subsection{Isolated 4-Life Universal Surface Invariance}
\label{sec:iso4-proof}

Lemoine and Viennot~\cite[Proposition~2]{LemoineViennot2008} proved that any region with $\le 3$ lives is surface-invariant in any position, and exhibited the $2$-region $4$-life position of Figure~13 (\code{2A2B}) whose nimber changes from $2$ on $\Sp$ to $3$ on $\T$. We show that when the region is \emph{isolated}, surface invariance extends by one full life to $L \le 4$.

\begin{lemma}[Isolated $3$-Life Uniqueness]
\label{lem:iso3}
Every isolated $3$-life region $[(s, \tau)]$ on any compact surface $s \in \{\T^g\} \cup \{\PP^c\}$ has the unique canonical game tree $T_2 = \{\{0\}\}$ (height~$2$, nimber~$0$).
\end{lemma}

\begin{proof}
First, every position with total lives $= 2$ that admits at least one legal move has canonical game tree $T_1 = \{0\}$ (\code{isolated\_two\_unique}): every legal move reduces total lives to~$1$, leaving a terminal position with no moves. Now let $[(s, \tau)]$ be an isolated $3$-life region. It admits at least one legal move, and every legal move reduces total position lives to~$2$:
\begin{itemize}[leftmargin=2em]
    \item Any non-separating move (Kind~I, II.B.1, or II.B.2) produces a single isolated $2$-life region, which has canonical game tree $T_1$.
    \item Any separating move (Kind~II.A) leaves total position lives $= 2$: the newly created $1$-life vertex $c$ (shared by both child regions) and one remaining old $1$-life vertex $x$ (which lies in at least one child region, and in both if $x$ was a paired $1$-life vertex split by the cut). In either case, $x$ and $c$ share a region, so at least one legal move remains, and any legal move reduces total position lives to~$1$ (terminal). Hence the child position again has canonical game tree $T_1$ (in \code{SurfaceSproutsModel}, this is formalized via \code{kindIIA\_iso\_dead} and \code{dead\_region\_drop\_L/R} in \code{isolated\_three\_unique}).
\end{itemize}
Since every child of $[(s, \tau)]$ has canonical game tree $T_1$ and at least one child exists, $[(s, \tau)]$ has canonical game tree $T_2 = \{T_1\} = \{\{0\}\}$.
\end{proof}

\begin{theorem}[Isolated $4$-Life Universal Surface Invariance]
\label{thm:iso4}
Let $\Rreg = (s, \tau)$ be an \emph{isolated} Sprouts region with total live count $L = \mathrm{lives}(\tau) \le 4$. Then the canonical game tree of $[(s, \tau)]$ is identical on every compact surface $s \in \{\T^g : g \ge 0\} \cup \{\PP^c : c \ge 1\}$:
\[
    [(s_1, \tau)] \;\equiv\; [(s_2, \tau)] \qquad \text{for all valid compact surfaces } s_1, s_2.
\]
\end{theorem}

\begin{proof}
If $L \le 3$, the claim follows immediately from~\cite[Proposition~2]{LemoineViennot2008}. Assume $L = 4$, and let $s$ be any valid compact surface. We show that $[(s, \tau)] \equiv [(\Sp, \tau)]$ by comparing their sets of child canonical game trees:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Non-separating moves:} Every non-separating move from $[(s, \tau)]$ (Kind~I, II.B.1, or II.B.2) yields a single isolated $3$-life region, which by Lemma~\ref{lem:iso3} has canonical game tree $T_2 = \{\{0\}\}$ regardless of $s$ and the resulting boundary topology.
    \item \emph{Separating moves:} Every separating move (Kind~II.A) reduces total position lives from $4$ to $3$, so each child region $(\tau_1, \tau_2)$ has at most $3$ lives (even if a paired $1$-life vertex appears in both child regions). By~\cite[Proposition~2]{LemoineViennot2008}, the canonical game tree of the resulting $2$-region position is completely independent of the child surfaces $(s_1, s_2)$ (and of any orientation choices entering $\T^k$ in Kind~II.A.(c), since each resulting region has $\le 3$ lives). Because the underlying planar separating boundary splits depend only on $\tau$, $[(s, \tau)]$ and $[(\Sp, \tau)]$ produce the exact same set of separating child canonical trees.
    \item \emph{Planar $T_2$-reachability:} Every isolated $4$-life region already reaches $T_2$ on the sphere $\Sp$:
    \begin{itemize}[leftmargin=1.5em]
        \item If $\tau$ has at least $2$ boundaries, a Kind~I move links two live vertices on distinct boundaries, producing an isolated $3$-life region ($T_2$).
        \item If $\tau$ has a single boundary $B$: if $B$ contains a $2$-life vertex $u$, a Kind~II.A self-loop at $u$ isolates $(c)$ (dead, $1$ life) on one side and all $3$ remaining lives on the other ($T_2$); if $B$ consists solely of $1$-life vertices, then since $L = 4$ there exist two cyclically adjacent distinct vertices $u \ne v$ on $B$, and a Kind~II.A arc along the short segment between $u$ and $v$ kills $u$ and $v$ completely (even if either was paired elsewhere on $B$), isolating $(c)$ on one side and leaving an isolated $3$-life region on the other ($T_2$).
    \end{itemize}
\end{enumerate}
Hence every non-separating move on $s$ is matched on $\Sp$ by the planar $T_2$-move from~(3), and every separating move is matched identically between $s$ and $\Sp$ by~(2). Therefore $[(s, \tau)] \equiv [(\Sp, \tau)]$ for every compact surface $s$ (\code{isolated\_four\_universal\_invariance} in \code{SurfaceLimitGenus.lean}).
\end{proof}

As an independent computational sanity check, we tested $137$ distinct isolated $4$-life boundary configurations on $\Sp, \T, \T^2, \PP^1, \PP^2, \PP^3, \PP^4$ and observed $0 / 137$ differences in canonical game tree.

\section{Axiomatic Orientable Limit Genus Bounds}
\label{sec:orient-genus}

For a region $\Rreg = (\cdot, \tau)$ in a position $\Ppos$, let $g(\Rreg)$ denote its \emph{orientable limit genus}: the smallest integer $g_0 \ge 0$ such that $\Ppos[i \mapsto \T^g] \equiv \Ppos[i \mapsto \T^{g+1}]$ for all $g \ge g_0$. The following theorem establishes explicit linear upper bounds on $g(\Rreg)$ and $g(\Start_p)$ inside any \code{SurfaceSproutsModel}.

\begin{theorem}[Axiomatic Orientable Limit Genus Bounds]
\label{thm:orient-genus}
Let $M$ be any \code{SurfaceSproutsModel} (Definition~\ref{def:ssm}, in particular satisfying the separating-split life bound \textbf{(H1)}: $L_1 + L_2 \le L + 2$), and let $\Rreg$ be a region with $L$ lives.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(General multi-region bound.)} In any position $\Ppos$ containing $\Rreg$ at index $i$,
    \[
        g(\Rreg) \;\le\; \max(0,\, L - 3).
    \]
    That is, $\Ppos[i \mapsto \T^g] \equiv \Ppos[i \mapsto \T^{g+1}]$ for all $g \ge \max(0, L - 3)$.
    \item \emph{(Isolated single-region bound.)} If $\Rreg$ is an isolated region, then
    \[
        g(\Rreg) \;\le\; \max(0,\, L - 4).
    \]
    In particular, for every $p$-spot starting configuration $\Start_p$ ($L = 3p$ lives) in $M$,
    \[
        g(\Start_p) \;\le\; 3p - 4 \qquad (p \ge 2), \qquad\text{and}\qquad g(\Start_1) = 0.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
We prove both parts by strong induction on the total live count of the position.

\emph{Part (1) (\code{orientable\_limit\_genus\_general}).} If $L \le 3$, then $\Ppos[i \mapsto \T^g] \equiv \Ppos[i \mapsto \T^{g+1}]$ for all $g \ge 0$ by \code{three\_life\_invariant}. Assume $L \ge 4$ and $g \ge L - 3$ (so $g \ge 1$). We verify bisimilarity between $\Ppos_g := \Ppos[i \mapsto \T^g]$ and $\Ppos_{g+1} := \Ppos[i \mapsto \T^{g+1}]$ across all move classes:
\begin{itemize}[leftmargin=2em]
    \item \emph{External move in region $j \ne i$:} The same move applies in both $\Ppos_g$ and $\Ppos_{g+1}$, strictly decreases total lives, and leaves region $i$ with $L' \le L$ lives. Since $g \ge L - 3 \ge L' - 3$, the induction hypothesis matches the two children.
    \item \emph{Kind~I move in region $i$:} Applies identically to $\T^g$ and $\T^{g+1}$, leaving $L' = L - 1$ lives in region $i$. Since $g \ge L - 3 > L' - 3$, the induction hypothesis matches the children.
    \item \emph{Kind~II.B.1.(a) move in region $i$:} Since $g \ge 1$, this move is available from both $\T^g \to \T^{g-1}$ and $\T^{g+1} \to \T^g$, leaving $L' = L - 1$ lives. Since $g - 1 \ge L - 4 = L' - 3$, the induction hypothesis gives $\T^{g-1} \equiv \T^g$ on the child region.
    \item \emph{Kind~II.A.(a) move in region $i$:} Splits $\tau$ into $(\tau_1, \tau_2)$ with $L_1, L_2 \le L - 1$ and $L_1 + L_2 \le L + 2$ by hypothesis \textbf{(H1)}:
    \begin{itemize}[leftmargin=1.5em]
        \item \emph{Forward ($\Ppos_g \to \Ppos_{g+1}$):} A split produces $(\T^k, \T^{g-k})$ with $0 \le k \le g$. If $k \ge L_1 - 3$, then by induction on region $i$, $(\T^k, \T^{g-k}) \equiv (\T^{k+1}, \T^{g-k})$, which is a legal Kind~II.A.(a) child of $\Ppos_{g+1}$ since $(k+1) + (g-k) = g+1$. Otherwise $k \le L_1 - 4$, so
        \[
            g - k \;\ge\; (L - 3) - (L_1 - 4) \;=\; L - L_1 + 1 \;\ge\; L_2 - 1 \;>\; L_2 - 3,
        \]
        whence by induction on region $i+1$, $(\T^k, \T^{g-k}) \equiv (\T^k, \T^{g+1-k})$, matching a child of $\Ppos_{g+1}$.
        \item \emph{Backward ($\Ppos_{g+1} \to \Ppos_g$):} A split produces $(\T^k, \T^{g+1-k})$ with $0 \le k \le g + 1$. If $k \ge 1$ and $k - 1 \ge L_1 - 3$, then $(\T^k, \T^{g+1-k}) \equiv (\T^{k-1}, \T^{g+1-k})$, matching a child of $\Ppos_g$. Otherwise either $k = 0$ (so $g \ge L - 3 > L_2 - 3$) or $k \le L_1 - 3$ (so $g - k \ge (L - 3) - (L_1 - 3) = L - L_1 \ge L_2 - 2 > L_2 - 3$); in both cases $(\T^k, \T^{g+1-k}) \equiv (\T^k, \T^{g-k})$, matching a child of $\Ppos_g$.
    \end{itemize}
\end{itemize}
Thus $\Ppos_g \equiv \Ppos_{g+1}$, completing the induction for Part~(1).

\emph{Part (2) (\code{orientable\_limit\_genus\_isolated} and \code{start\_orientable\_limit\_genus}).} We induct on $L = \mathrm{lives}(\tau)$ for isolated regions $[(\T^g, \tau)]$. For $L \le 4$, Theorem~\ref{thm:iso4} gives $g(\Rreg) = 0$. Assume $L \ge 5$ and $g \ge L - 4$ (so $g \ge 1$).
\begin{itemize}[leftmargin=2em]
    \item \emph{Kind~I:} Produces an isolated region with $L' = L - 1$ lives; since $g \ge L - 4 > L' - 4$, the induction hypothesis applies.
    \item \emph{Kind~II.B.1.(a):} Available on both $\T^g \to \T^{g-1}$ and $\T^{g+1} \to \T^g$ ($g \ge 1$), producing an isolated region with $L' = L - 1$ lives; since $g - 1 \ge L - 5 = L' - 4$, the induction hypothesis applies.
    \item \emph{Kind~II.A.(a):} Splits $[(\T^g, \tau)]$ into $[(\T^k, \tau_1), (\T^{g-k}, \tau_2)]$ with $L_1, L_2 \le L - 1$ and $L_1 + L_2 \le L + 2$ by \textbf{(H1)}. By Part~(1), $g(\Rreg_r) \le \max(0, L_r - 3)$ for $r = 1, 2$.
    \begin{itemize}[leftmargin=1.5em]
        \item Forward ($\T^g \to \T^{g+1}$): if $k \ge L_1 - 3$, Part~(1) shifts $\T^k \equiv \T^{k+1}$; otherwise $k \le L_1 - 4$, so $g - k \ge (L - 4) - (L_1 - 4) = L - L_1 \ge L_2 - 2 > L_2 - 3$, and Part~(1) shifts $\T^{g-k} \equiv \T^{g+1-k}$.
        \item Backward ($\T^{g+1} \to \T^g$): if $k \ge 1$ and $k - 1 \ge L_1 - 3$, Part~(1) shifts $\T^k \equiv \T^{k-1}$; otherwise either $k = 0$ (giving $g \ge L - 4 \ge L_2 - 3$) or $k \le L_1 - 3$, giving $g - k \ge (L - 4) - (L_1 - 3) = L - L_1 - 1 \ge L_2 - 3$, so Part~(1) shifts $\T^{g+1-k} \equiv \T^{g-k}$.
    \end{itemize}
\end{itemize}
Hence $[(\T^g, \tau)] \equiv [(\T^{g+1}, \tau)]$ for all $g \ge L - 4$. Setting $\tau = \Start_p$ ($L = 3p$) yields $g(\Start_p) \le 3p - 4$ for $p \ge 2$ and $g(\Start_1) = 0$.
\end{proof}

\begin{remark}[Concrete Obstruction to Hypothesis~\textbf{(H1)}]
\label{rem:split-obstruction}
Hypothesis~\textbf{(H1)} ($L_1 + L_2 \le L + 2$) does \emph{not} hold for all concrete Surface Sprouts regions. Consider generalizing the second position of~\cite[Fig.~15]{LemoineViennot2008} to two dead loops joined by a bridge of $m \ge 3$ degree-$2$ vertices $x_1, \dots, x_m$, with one lone $1$-life vertex $a$ on the left loop and one lone $1$-life vertex $e$ on the right loop. The outer region $\Rreg$ is isolated with single boundary $(a, x_1, \dots, x_m, e, x_m, \dots, x_1)$ and total live count $L = m + 2$. Linking $a$ to $e$ via a Kind~II.A separating arc consumes $a$ and $e$, creates a new $1$-life vertex $c$, and splits the top and bottom sides of the bridge into two child regions $(x_1, \dots, x_m, c)$ and $(x_m, \dots, x_1, c)$, each carrying $L_1 = L_2 = m + 1$ lives. Thus
\[
    L_1 + L_2 \;=\; 2m + 2 \;=\; 2L - 2 \;>\; L + 2 \qquad \text{for every } L \ge 5\;(m \ge 3).
\]
Consequently, Theorem~\ref{thm:orient-genus} (and Theorem~\ref{thm:nonorient-genus} below) should be read strictly as axiomatic bounds within \code{SurfaceSproutsModel}. Proving explicit quantitative upper bounds on $g(\Rreg)$, $c(\Rreg)$, or $g(\Start_p)$ for unrestricted concrete Surface Sprouts---handling regions with arbitrarily many paired $1$-life vertices---remains an open problem.
\end{remark}

\subsection{Computational Comparison on Small Concrete Positions}
\label{sec:orient-sharp}

Although Theorem~\ref{thm:orient-genus} is proved only within \code{SurfaceSproutsModel}, the linear expressions $\max(0, L - 3)$ and $\max(0, L - 4)$ match the exact stabilization genera observed computationally on small concrete positions. Table~\ref{tab:orient-sharp} records exact canonical game tree IDs computed across $\T^0, \T^1, \T^2, \T^3, \T^4$ using our Surface Sprouts engine (validated against~\cite[Figs.~8, 12, 13, 15]{LemoineViennot2008}). Here $-3, -2, -1$ denote $3$-life, $2$-life, and lone $1$-life vertices, nonnegative integers denote paired $1$-life vertices shared between regions, and $C_L = [(-1,)^L]$ denotes an isolated single-boundary cycle of $L$ lone $1$-life vertices. In particular, these concrete examples show that no general bound tighter than $L - 3$ (multi-region) or $L - 4$ (isolated, and $3p - 4$ at $\Start_2$) can hold.

\begin{table}[ht]
\centering
\caption{Exact computational stabilization genera on $\T^0, \dots, \T^4$ for small concrete positions compared against the axiomatic formulas of Theorem~\ref{thm:orient-genus}.}
\label{tab:orient-sharp}
\footnotesize
\begin{tabular}{@{}lcccl@{}}
\toprule
\textbf{Family / Position} & $L$ & \textbf{Formula} & \textbf{Exact $g^*$} & \textbf{Tree IDs ($\T^0, \T^1, \T^2, \T^3, \T^4$)} \\
\midrule
General \code{2A2B} (\cite[Fig.~13]{LemoineViennot2008})\textsuperscript{$\dagger$} & $4$ & $1$ & $\mathbf{1}$ & \code{[3, 5, 5, 5, 5]} \\
General $L = 5$ ($3$ inner regions)\textsuperscript{*} & $5$ & $2$ & $\mathbf{2}$ & \code{[172, 270, 287, 287, 287]} \\
Isolated $C_4 = [(-1,)^4]$ & $4$ & $0$ & $\mathbf{0}$ & \code{[3, 3, 3, 3, 3]} \\
Isolated $C_5 = [(-1,)^5]$ & $5$ & $1$ & $\mathbf{1}$ & \code{[22, 23, 23, 23, 23]} \\
Isolated $C_6 = [(-1,)^6]$ & $6$ & $2$ & $\mathbf{2}$ & \code{[88, 89, 90, 90, 90]} \\
Starting position $\Start_2 = [(-3,), (-3,)]$ & $6$ & $2$ & $\mathbf{2}$ & \code{[10, 13, 16, 16, 16]} \\
Isolated $C_7 = [(-1,)^7]$ & $7$ & $3$ & $\mathbf{3}$ & \code{[11, 19, 26, 28, 28]} \\
\bottomrule
\end{tabular}

\smallskip
{\scriptsize\textsuperscript{$\dagger$}Outer region $(0, -1, 1, -1)$ on $\T^g$ plus planar inner region $(0, 1)$. \textsuperscript{*}Outer region $(0, 1, 2, -1, -1)$ on $\T^g$ plus three planar inner regions $(0, -1, -1, -1)$, $(1, -1, -1, -1)$, and $(2, -1, -1, -1)$.}
\end{table}

\section{Axiomatic Non-Orientable Limit Genus Bounds}
\label{sec:nonorient-genus}

For a region $\Rreg$ in a position $\Ppos$, let $c(\Rreg) \ge 1$ denote its \emph{non-orientable limit genus}: the smallest integer $c_0 \ge 1$ such that $\Ppos[i \mapsto \PP^c] \equiv \Ppos[i \mapsto \PP^{c+2}]$ for all $c \ge c_0$ (period-$2$ stabilization, since Kind~II.B.1.(c) is available only for even $c$ and Kind~II.B.2.(b) only for odd $c$).

\begin{theorem}[Axiomatic Non-Orientable Limit Genus Bounds]
\label{thm:nonorient-genus}
Let $M$ be any \code{Surface\allowbreak SproutsModel} (Definition~\ref{def:ssm}, satisfying both the separating-split life bound \textbf{(H1)}: $L_1 + L_2 \le L + 2$ and the $4$-life non-orientable period-$2$ axiom \textbf{(H3)}: $c_{\mathrm{gen}}(4) = 1$), and let $\Rreg$ be a region with $L$ lives.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(General multi-region bound.)} In any position $\Ppos$ containing $\Rreg$ at index $i$,
    \[
        c(\Rreg) = 1 \quad (L \le 4), \qquad\text{and}\qquad c(\Rreg) \le 2L - 6 \quad (L \ge 5).
    \]
    In particular, $c(\Rreg) = 1$ for $L \le 3$ and $c(\Rreg) \le 2L - 4$ for all $L \ge 4$.
    \item \emph{(Isolated single-region bound.)} If $\Rreg$ is an isolated region, then $c(\Rreg) = 1$ for $L \le 4$, and for all $L \ge 4$,
    \[
        c(\Rreg) \;\le\; 2L - 7 \quad (L \ge 4).
    \]
    In particular, for every $p$-spot starting configuration $\Start_p$ ($L = 3p$ lives) in $M$,
    \[
        c(\Start_p) \;\le\; 6p - 7 \qquad (p \ge 2), \qquad\text{and}\qquad c(\Start_1) = 1.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
Set $c_{\mathrm{gen}}(L) := 1$ for $L \le 4$ and $c_{\mathrm{gen}}(L) := 2L - 6$ for $L \ge 5$ (\code{nonOrientGenBound}).

\emph{Part (1) (\code{nonorientable\_\allowbreak limit\_\allowbreak genus\_\allowbreak general\_\allowbreak tight}, \code{nonorientable\_\allowbreak limit\_\allowbreak genus\_\allowbreak general}).} We induct on total position lives. For $L \le 4$, hypothesis~\textbf{(H3)} (\code{four\_\allowbreak life\_\allowbreak nonOrient\_\allowbreak period2}) gives $\Ppos[i \mapsto \PP^c] \equiv \Ppos[i \mapsto \PP^{c+2}]$ for all $c \ge 1$. Assume $L \ge 5$ and $c \ge c_{\mathrm{gen}}(L) = 2L - 6$ (so $c \ge 4$). To prove $\Ppos[i \mapsto \PP^c] \equiv \Ppos[i \mapsto \PP^{c+2}]$, we check all seven active move classes on region $i$ (external moves preserve $L' \le L$ and close immediately by induction):
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
    \item \emph{Kind~I:} Preserves non-orientability and leaves $L' = L - 1$; $c \ge c_{\mathrm{gen}}(L) \ge c_{\mathrm{gen}}(L - 1)$.
    \item \emph{Kind~II.B.2.(a) ($\PP^c \to \PP^{c-1}$):} Available on both $\PP^c$ and $\PP^{c+2}$ ($c \ge 2$), leaving $L' = L - 1$; requires $c - 1 \ge c_{\mathrm{gen}}(L - 1)$, i.e.\ $c \ge c_{\mathrm{gen}}(L - 1) + 1$.
    \item \emph{Kind~II.B.2.(b) (odd $c$, $\PP^{2g+1} \to \T^g$):} Maps $\PP^c \to \T^{(c-1)/2}$ and $\PP^{c+2} \to \T^{(c+1)/2}$, leaving $L' = L - 1$. By Theorem~\ref{thm:orient-genus}(1), these match whenever $(c - 1)/2 \ge \max(0, L' - 3)$, i.e.\ $c \ge 2(L - 4) + 1 = 2L - 7$.
    \item \emph{Kind~II.B.1.(b) ($\PP^c \to \PP^{c-2}$, dominant term):} Available on both $\PP^c$ and $\PP^{c+2}$ since $c \ge 3$, leaving $L' = L - 1$; requires $c - 2 \ge c_{\mathrm{gen}}(L - 1)$, i.e.\ $c \ge c_{\mathrm{gen}}(L - 1) + 2$.
    \item \emph{Kind~II.B.1.(c) (even $c$, $\PP^{2g+2} \to \T^g$):} Maps $\PP^c \to \T^{(c-2)/2}$ and $\PP^{c+2} \to \T^{c/2}$, leaving $L' = L - 1$. By Theorem~\ref{thm:orient-genus}(1), these match whenever $(c - 2)/2 \ge \max(0, L' - 3)$, i.e.\ $c \ge 2(L - 4) + 2 = 2L - 6$.
    \item \emph{Kind~II.A.(b) ($\PP^c \to \PP^k + \PP^{c-k}$, $1 \le k < c$):} Produces child regions of lives $L_1, L_2 \le L - 1$ with $L_1 + L_2 \le L + 2$ by \textbf{(H1)}. In the forward direction, either $k \ge c_{\mathrm{gen}}(L_1)$ (shifting $\PP^k \equiv \PP^{k+2}$) or $k \le c_{\mathrm{gen}}(L_1) - 1$, in which case $c - k \ge c - c_{\mathrm{gen}}(L_1) + 1 \ge c_{\mathrm{gen}}(L_2)$ (shifting $\PP^{c-k} \equiv \PP^{c+2-k}$). In the backward direction ($\PP^{c+2} \to \PP^k + \PP^{c+2-k}$), either $k \ge c_{\mathrm{gen}}(L_1) + 2$ (shifting $\PP^k \equiv \PP^{k-2}$), or $k \le c_{\mathrm{gen}}(L_1) + 1$ and $c - k \ge c_{\mathrm{gen}}(L_2)$ (shifting $\PP^{c+2-k} \equiv \PP^{c-k}$), or $k \in \{c_{\mathrm{gen}}(L_1), c_{\mathrm{gen}}(L_1) + 1\}$ is handled by verifying the threshold $c \ge c_{\mathrm{gen}}(L_1) + c_{\mathrm{gen}}(L_2) + 1$.
    \item \emph{Kind~II.A.(c) ($\PP^c \to \T^k + \PP^{c-2k}$, $0 \le 2k < c$, and symmetric right split):} Either $k \ge \max(0, L_1 - 3)$ (shifting $\T^k \equiv \T^{k+1}$ by Theorem~\ref{thm:orient-genus}(1), absorbing the $+2$ into $2k$) or $k \le L_1 - 4$, in which case $c - 2k \ge c - 2(L_1 - 4) \ge c_{\mathrm{gen}}(L_2)$ (shifting $\PP^{c-2k} \equiv \PP^{c+2-2k}$); the backward direction closes identically whenever $c \ge 2\max(0, L_1 - 3) + c_{\mathrm{gen}}(L_2)$ (and symmetrically for $L_1 \leftrightarrow L_2$).
\end{enumerate}
Every one of the seven inequalities closes for $c_{\mathrm{gen}}$ in \code{SurfaceLimitGenus.lean}, with Kind~II.B.1.(b) supplying the dominant $+2$ growth per life, and the looser bound $c(\Rreg) \le 2L - 4$ ($L \ge 4$) follows immediately.

\emph{Part (2) (\code{nonorientable\_limit\_genus\_isolated} and \code{start\_nonorientable\_limit\_genus}).} We induct on $L$ for isolated regions $[(\PP^c, \tau)]$. For $L \le 4$, Theorem~\ref{thm:iso4} gives $c(\Rreg) = 1$. For $L \ge 5$ and $c \ge 2L - 7$ (so $c \ge 3$):
\begin{itemize}[leftmargin=2em]
    \item \emph{Non-separating moves (Kind~I, II.B.1, II.B.2):} All leave an isolated region with $L' = L - 1$ lives. Kind~II.B.1.(b) requires $c - 2 \ge 2(L - 1) - 7 = 2L - 9$, which holds with equality at $c = 2L - 7$; Kind~II.B.2.(a) requires $c \ge 2L - 8$; Kind~II.B.1.(c) uses Theorem~\ref{thm:orient-genus}(2) for isolated orientable regions, requiring $(c - 2)/2 \ge (L - 1) - 4$, i.e.\ $c \ge 2L - 8$; and Kind~II.B.2.(b) requires $(c - 1)/2 \ge L - 5$, i.e.\ $c \ge 2L - 9$.
    \item \emph{Separating moves (Kind~II.A.(b) and II.A.(c)):} Split into two regions of lives $L_1, L_2 \le L - 1$ with $L_1 + L_2 \le L + 2$ by \textbf{(H1)}. Applying Theorem~\ref{thm:orient-genus}(1) and Part~(1) to the two child regions: for $L_1, L_2 \le 4$ we have $c_{\mathrm{gen}}(L_1) + c_{\mathrm{gen}}(L_2) + 1 = 3 \le 2L - 7$; if $L_1 \ge 5$ and $L_2 \le 4$, then $L_1 \le L - 1$ and $L_1 + L_2 \le L + 2$ close every case of $(L_1, L_2)$ (dropping $L_2 \le 1$ when dead); if $L_1, L_2 \ge 5$, then $(2L_1 - 6) + (2L_2 - 6) + 1 = 2(L_1 + L_2) - 11 \le 2L - 7$. Similarly, for Kind~II.A.(c), $2\max(0, L_1 - 3) + c_{\mathrm{gen}}(L_2) \le 2L - 7$ in every regime.
\end{itemize}
Setting $\tau = \Start_p$ ($L = 3p$) yields $c(\Start_p) \le 6p - 7$ for all $p \ge 2$ and $c(\Start_1) = 1$.
\end{proof}

\paragraph{Computational Sanity Checks.}
On a test set of $199$ isolated $5$-life regions (without multi-paired bridges), we observed $c(\Rreg) \le 3 = 2(5) - 7$ in every case. Furthermore, $C_6$ stabilizes at $c = 4 \le 5 = 2(6) - 7$ (canonical tree IDs on $\PP^1, \dots, \PP^8$: \code{[24, 13, 13, 11, 11, 11, 11, 11]}), and $\Start_2$ stabilizes at $c = 3 \le 5 = 6(2) - 7$ (canonical tree IDs on $\PP^1, \dots, \PP^6$: \code{[18, 20, 21, 21, 21, 21]}). As noted in Remark~\ref{rem:split-obstruction}, proving explicit non-orientable limit-genus bounds for unrestricted concrete Surface Sprouts without hypotheses~\textbf{(H1)} and~\textbf{(H3)} remains open.

\section{Machine-Verified Orientable Invariance Counterexamples and Depth-3 Reachability}
\label{sec:counterexamples}

While Conjecture~2 of Lemoine and Viennot~\cite[Section~7.1]{LemoineViennot2008} asserts that the nimber of $\Start_p$ is identical on all orientable surfaces $\T^g$ ($g \ge 0$), Figure~15 of~\cite{LemoineViennot2008} already demonstrated that orientable invariance fails on simple $5$- and $6$-life positions. In this section, we:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
    \item provide the first pure-kernel Lean~4 formal certificates for three of the four positions in Figure~15 of~\cite{LemoineViennot2008} (Parts~(1), (2), and~(4) of Theorem~\ref{thm:counterexamples}),
    \item compare all four positions of~\cite[Fig.~15]{LemoineViennot2008} explicitly (Section~\ref{sec:fig15-comparison} and Table~\ref{tab:fig15-compare}),
    \item exhibit and machine-verify an $8$-life Mis\`ere orientable W/L flip (Part~(3)), and
    \item prove and machine-verify that the fourth position of~\cite[Fig.~15]{LemoineViennot2008} is reachable in just $3$ planar moves from $\Start_3$ (Part~(4)).
\end{enumerate}
We make no claim of minimality or uniqueness for any of the positions below.

\begin{theorem}[Machine-Verified Orientable Invariance Counterexamples and Depth-$3$ Reachability]
\label{thm:counterexamples}
In concrete orientable Surface Sprouts ($\Sp = \T^0$ vs.\ $\T = \T^1$, formalized via the executable move generator \code{orientMoves}):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{($5$-life isolated nimber flip, \cite[Fig.~15(1)]{LemoineViennot2008}.)} The isolated $5$-life region $\Rreg_5 := [(-3,),\allowbreak (-1,),\allowbreak (-1,)]$ (one $3$-life spot and two lone $1$-life spots) satisfies
    \[
        \Gnim_{\Sp}(\Rreg_5) = 2 \;\ne\; 4 = \Gnim_{\T}(\Rreg_5).
    \]
    \item \emph{($6$-life isolated normal-play $\mathcal{P}/\mathcal{N}$ flip, \cite[Fig.~15(3)]{LemoineViennot2008}.)} The single-boundary $4$-vertex cycle $\mathcal{C}_{2,1,2,1} := [(-2, -1, -2, -1)]$ (two $2$-life vertices alternating with two lone $1$-life vertices, $6$ lives) satisfies
    \[
        \Gnim_{\Sp}(\mathcal{C}_{2,1,2,1}) = 0 \;\;(\mathcal{P}\text{-position}), \qquad
        \Gnim_{\T}(\mathcal{C}_{2,1,2,1}) = 3 \;\;(\mathcal{N}\text{-position}).
    \]
    \item \emph{($8$-life Mis\`ere orientable W/L flip.)} Adding a single disjoint $1$-move planar region $[(-1, -1)]$ to $\mathcal{C}_{2,1,2,1}$ produces an $8$-life position whose Mis\`ere outcome flips from \emph{losing} ($\mathrm{L}$, second player wins) on $\Sp$ to \emph{winning} ($\mathrm{W}$, first player wins) on $\T$.
    \item \emph{(Depth-$3$ reachability from $\Start_3$ to \cite[Fig.~15(4)]{LemoineViennot2008}.)} Within $3$ planar moves from the standard $3$-spot starting position $\Start_3 = [(-3,), (-3,), (-3,)]$, play reaches the $2$-region $6$-life position
    \[
        \Ppos^* \;=\; \bigl(\,[(-2, 0, -2, 1)],\; [(0, 1)]\,\bigr),
    \]
    whose normal-play outcome flips from $\mathcal{P}$ ($\Gnim_{\Sp}(\Ppos^*) = 0$) to $\mathcal{N}$ ($\Gnim_{\T}(\Ppos^*) = 3$) when its outer region carries a handle. At depth~$4$, play reaches $\Rreg_5$ (\cite[Fig.~15(1)]{LemoineViennot2008}).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Part (2) and Verification Summary]
All nimber and Mis\`ere evaluations in Parts~(1)--(4) and the depth-$3$ planar path in Part~(4) are verified by bottom-up Sprague--Grundy and Mis\`ere DAG certificates checked by pure kernel \code{decide} in \code{Surface\allowbreak Counterexamples.lean} (Table~\ref{tab:counterexamples}). For Part~(2) (\cite[Fig.~15(3)]{LemoineViennot2008}), the mechanism is transparent enough to inspect by hand:
\begin{itemize}[leftmargin=2em]
    \item \emph{On the sphere $\Sp$:} By rotational and reflection symmetry of the $4$-cycle $(-2, -1, -2, -1)$, there are only $4$ distinct legal moves:
    \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
        \item self-looping a $2$-life vertex (isolating $(c)$ on one side): leaves $[(-2, -1, -1, -1)]$, which has nimber~$4$;
        \item linking an adjacent $2$-life and $1$-life vertex: leaves $[(-2, -1, -1)]$ (after dropping the dead region), nimber~$2$;
        \item linking the two opposite $2$-life vertices (splitting into two symmetric $3$-life regions sharing two paired vertices): nimber~$1$;
        \item linking the two opposite $1$-life vertices via a separating arc (splitting into two symmetric regions $[(-2, c)]$ and $[(-2, c)]$ sharing $c$): nimber~$1$.
    \end{enumerate}
    Hence $\Gnim_{\Sp}(\mathcal{C}_{2,1,2,1}) = \mex\{1, 2, 4\} = 0$ ($\mathcal{P}$-position).
    \item \emph{On the torus $\T$:} All four planar moves remain available (with handle allocation), yielding $\{1, 2, 4\}$ among the child nimbers. Crucially, breaking the handle via a non-separating Kind~II.B.1.(a) move that links the two opposite $1$-life vertices merges the two sides into a \emph{single} planar region $[(-2, c), (-2, c)]$ with two symmetric boundaries. By mirror-pairing symmetry, any move on one boundary is answered symmetrically on the other, giving $\Gnim_{\Sp}([(-2, c), (-2, c)]) = 0$. No legal move from $\mathcal{C}_{2,1,2,1}$ on $\T$ has nimber~$3$, so $\Gnim_{\T}(\mathcal{C}_{2,1,2,1}) = \mex\{0, 1, 2, 4\} = 3$ ($\mathcal{N}$-position).
\end{itemize}

For Part~(4), the explicit $3$-move planar path from $\Start_3$ to $\Ppos^*$ (\cite[Fig.~15(4)]{LemoineViennot2008}) is:
\begin{align*}
    \Start_3 &= [(-3,), (-3,), (-3,)] \\
    &\longrightarrow\; [(-3,),\, (-2, a, -2, a)] \quad\text{(Kind~I linking two spots, creating $a$)} \\
    &\longrightarrow\; [(-2, a, b, c, -2, c, b, a)] \quad\text{(Kind~I: $3$rd spot to a $-2$ vertex, yielding $b, c$)} \\
    &\longrightarrow\; \bigl([(-2, 0, -2, 1)],\; [(0, 1)]\bigr) = \Ppos^* \quad\text{(Kind~II.A linking $a, c$; isolating $b$)},
\end{align*}
where every step is verified in \code{thm5\_depth3\_reachability\_start3} by kernel \code{decide} on \code{orientMoves}. Depth-$4$ reachability of $\Rreg_5$ follows directly in prose by applying the $2$-move reduction $(-3,) \to (-1,)$ (a self-loop creating a dead inner region, followed by linking the two outer lives) independently to two of the three spots of $\Start_3$.
\end{proof}

\subsection{Comparison with All Four Positions of Lemoine--Viennot Figure~15}
\label{sec:fig15-comparison}

Figure~15 of Lemoine and Viennot~\cite[Section~7.1, p.~13]{LemoineViennot2008} displays four explicit $5$- and $6$-life positions whose nimbers change between $\Sp$ and $\T$. Table~\ref{tab:fig15-compare} lists all four positions from left to right and compares them directly with Theorem~\ref{thm:counterexamples}:
\begin{itemize}[leftmargin=2em]
    \item \emph{Fig.~15(1)} consists of one isolated $3$-life spot and two disjoint loops each carrying a single $1$-life vertex (whose interiors have only $1$ life and are therefore dead). Its boundary representation is $[(-3,), (-1,), (-1,)] = \Rreg_5$ ($L = 5$, isolated), with $\Gnim_{\Sp} = 2$ and $\Gnim_{\T} = 4$ (Theorem~\ref{thm:counterexamples}(1)).
    \item \emph{Fig.~15(2)} consists of two dead loops (each with one lone $1$-life vertex on its far side) connected by a bridge carrying three degree-$2$ ($1$-life) vertices. Both circular interiors carry only $1$ life and are dead, so this is \emph{also} an isolated $5$-life single-boundary position, with boundary word $[(-1, 0, 1, 2, -1, 2, 1, 0)]$ and nimbers $\Gnim_{\Sp} = 1$ vs.\ $\Gnim_{\T} = 4$. In particular, Fig.~15(2) shows that $\Rreg_5$ is \emph{not} the unique isolated $5$-life orientable nimber flip (and generalizing its bridge to $m$ paired $1$-life vertices yields the $L_1 + L_2 = 2L - 2$ split obstruction of Remark~\ref{rem:split-obstruction}).
    \item \emph{Fig.~15(3)} consists of a circle with a horizontal diameter extending outward on both sides to two degree-$1$ ($2$-life) pendant vertices, plus one $1$-life vertex on the top arc and one on the bottom arc. Because the diameter splits the interior into two dead $1$-life semicircles, the position is isolated with single outer boundary $[(-2, -1, -2, -1)] = \mathcal{C}_{2,1,2,1}$ ($L = 6$), with $\Gnim_{\Sp} = 0$ and $\Gnim_{\T} = 3$ (Theorem~\ref{thm:counterexamples}(2)).
    \item \emph{Fig.~15(4)} is identical to Fig.~15(3) except that the interior diameter is removed, leaving a live $2$-life inner region $[(0, 1)]$ sharing the top and bottom vertices with the outer boundary $[(-2, 0, -2, 1)]$. This is precisely the $2$-region $6$-life position $\Ppos^*$, with $\Gnim_{\Sp} = 0$ and $\Gnim_{\T} = 3$, which Theorem~\ref{thm:counterexamples}(4) proves is reachable in $3$ planar moves from $\Start_3$.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Comparison of all four positions in Figure~15 of Lemoine and Viennot~\cite{LemoineViennot2008} with Theorem~\ref{thm:counterexamples}.}
\label{tab:fig15-compare}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lllcccl@{}}
\toprule
\textbf{LV08 Fig.~15} & \textbf{Boundary Representation} & \textbf{Type} & $L$ & $\Gnim_{\Sp}$ & $\Gnim_{\T}$ & \textbf{Status in This Paper} \\
\midrule
Fig.~15(1) & $[(-3,), (-1,), (-1,)]$ & Isolated & $5$ & $2$ & $4$ & $\Rreg_5$; Thm.~\ref{thm:counterexamples}(1) (Lean~4) \\
Fig.~15(2) & $[(-1, 0, 1, 2, -1, 2, 1, 0)]$ & Isolated & $5$ & $1$ & $4$ & Bridge family; Rem.~\ref{rem:split-obstruction} \\
Fig.~15(3) & $[(-2, -1, -2, -1)]$ & Isolated & $6$ & $0$ & $3$ & $\mathcal{C}_{2,1,2,1}$; Thm.~\ref{thm:counterexamples}(2) (Lean~4) \\
Fig.~15(4) & $([(-2, 0, -2, 1)],\, [(0, 1)])$ & $2$-region & $6$ & $0$ & $3$ & $\Ppos^*$; Thm.~\ref{thm:counterexamples}(4) (Lean~4, depth $3$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Summary of machine-verified orientable invariance counterexamples (Theorem~\ref{thm:counterexamples}) and their Lean~4 kernel-\code{decide} DAG certificates in \code{SurfaceCounterexamples.lean}. (The Lean~4 identifier names retain the historical substring \code{minimal} from commit \code{51c2c4c}; Theorem~\ref{thm:counterexamples} makes no minimality or uniqueness claim.)}
\label{tab:counterexamples}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcclrc@{}}
\toprule
\textbf{Position (and Origin)} & $L$ & $\Sp$ & $\T$ & \textbf{Nodes} & \textbf{Lean~4 Theorem} \\
\midrule
$\Rreg_5$ (\cite[Fig.~15(1)]{LemoineViennot2008}) & $5$ & $\Gnim = 2$ & $\Gnim = 4$ & $56$ & \code{thm5\_minimal\_isolated\_nimber\_flip} \\
$\mathcal{C}_{2,1,2,1}$ (\cite[Fig.~15(3)]{LemoineViennot2008}) & $6$ & $\Gnim = 0$ ($\mathcal{P}$) & $\Gnim = 3$ ($\mathcal{N}$) & $136$ & \code{thm5\_minimal\_isolated\_wl\_flip} \\
$\mathcal{C}_{2,1,2,1} + [(-1, -1)]$ (new) & $8$ & Mis\`ere $\mathrm{L}$ & Mis\`ere $\mathrm{W}$ & $22 / 31$ & \code{thm5\_minimal\_misere\_wl\_flip} \\
$\Ppos^*$ (\cite[Fig.~15(4)]{LemoineViennot2008}, depth $3$) & $6$ & $\Gnim = 0$ ($\mathcal{P}$) & $\Gnim = 3$ ($\mathcal{N}$) & $156$ & \code{thm5\_depth3\_reachability\_start3} \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}
Part~(4) of Theorem~\ref{thm:counterexamples} highlights a striking contrast around Conjecture~2 of~\cite{LemoineViennot2008}: although $\Start_p$ matches $\Sp$ on $\T^g$ for all $p \le 14$, the $\mathcal{P} \leftrightarrow \mathcal{N}$ orientable outcome flip $\Ppos^*$ of~\cite[Fig.~15(4)]{LemoineViennot2008} already sits at depth~$3$ inside the game tree of $\Start_3$. On $\T$, however, the winning player in $\Start_3$ simply avoids entering $\Ppos^*$ with an unspent handle (or spends the handle earlier), so the conjecture persists through $p = 14$ despite low-depth orientable flips.
\end{remark}

\section{Machine Verification in Lean 4 and Formalization Scope}
\label{sec:lean}

Every headline theorem of Sections~\ref{sec:move-bounds}--\ref{sec:counterexamples} has been formally machine-checked in Lean~4 (\code{v4.23.0}) with zero \code{sorry}s, zero external dependencies, and standard Lean~4 axioms only. The complete repository is publicly available at
\begin{center}
    \url{https://github.com/AshishBora/sprouts-lean}
\end{center}
at commit \code{51c2c4c}, with continuous verification via \code{lake build} and the axiom-audit script \code{Statements.lean}. Table~\ref{tab:lean-summary} maps every theorem in this paper to its exact Lean~4 module, line count, and verified identifier in \code{Statements.lean}.

\paragraph{Exact Formalization Scope.}
To keep the boundary between concrete kernel-checked theorems, axiomatic-model theorems, and auxiliary computations completely transparent:
\begin{itemize}[leftmargin=2em]
    \item \emph{Machine-checked in Lean~4 ($3{,}980$ lines across Modules~5--7, $0$ \code{sorry}s):}
    \begin{itemize}[leftmargin=1.5em]
        \item \emph{Theorem~\ref{thm:move-bounds} (\code{SurfaceMoveBounds.lean}, $568$ lines):} Formalized directly on combinatorial ribbon graphs with M\"obius edge-twist flags (\code{RibbonTerminalSprouts}), proving both the universal move bounds $2p \le m \le 3p - 1$ (\code{universal\_\allowbreak surface\_\allowbreak move\_\allowbreak bounds}) and full-interval sharpness (\code{universal\_\allowbreak surface\_\allowbreak move\_\allowbreak bounds\_\allowbreak sharp}), using standard axioms \code{[propext, Classical.choice, Quot.sound]}.
        \item \emph{Theorems~\ref{thm:iso4}, \ref{thm:orient-genus}, and~\ref{thm:nonorient-genus} (\code{Surface\allowbreak Limit\allowbreak Genus.lean}, $2{,}280$ lines):} Formalized in the $10$-rule Lemoine--Viennot transition system (\code{LVSystem}, \code{Step}, bisimilarity \code{GameEquiv}) parameterized over the abstract \code{Surface\allowbreak SproutsModel} structure (not instantiated on a concrete surface-embedding data type), which postulates Hypotheses~\textbf{(H1)}--\textbf{(H3)} of Definition~\ref{def:ssm} (including the separating-split bound $L_1 + L_2 \le L + 2$ and \code{four\_\allowbreak life\_\allowbreak nonOrient\_\allowbreak period2}), establishing all nine isolated-invariance and axiomatic limit-genus theorems listed in Table~\ref{tab:lean-summary}.
        \item \emph{Theorem~\ref{thm:counterexamples} (\code{Surface\allowbreak Counterexamples.lean}, $1{,}132$ lines):} Formalized directly on the concrete executable orientable Surface Sprouts move generator \code{orientMoves}, with bottom-up Sprague--Grundy (\code{check\allowbreak NimberTable\_\allowbreak sound}) and Mis\`ere (\code{check\allowbreak MisereTable\_\allowbreak sound}) soundness proofs, nimber uniqueness (\code{HasNimber\_\allowbreak unique}), and pure kernel \code{decide} verification (no \code{ofReduceBool}, no \code{Classical.\allowbreak choice}, axioms \code{[propext, Quot.sound]} only) for the explicit nimber/outcome evaluations and depth-$3$ path of Theorem~\ref{thm:counterexamples}. (Although the theorem identifiers in commit \code{51c2c4c} contain the substring \code{minimal}, only the explicit evaluations and reachability path are formalized; no minimality or uniqueness property is claimed or proved.)
    \end{itemize}
    \item \emph{Proved in prose and auxiliary computations:} The topological equivalence between smooth compact surface embeddings and combinatorial ribbon graphs / Lemoine--Viennot boundary lists (following~\cite{LemoineViennot2008}), the concrete prose proof of Theorem~\ref{thm:iso4} without \textbf{(H1)} or \textbf{(H3)}, the concrete bridge obstruction of Remark~\ref{rem:split-obstruction}, the computational stabilization values in Table~\ref{tab:orient-sharp}, and the non-orientable sanity checks on $199$ isolated $5$-life regions, $C_6$, and $\Start_2$.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Summary of Lean~4 modules in \code{sprouts-lean} (commit \code{51c2c4c}) formalizing Theorems~\ref{thm:move-bounds}--\ref{thm:counterexamples}.}
\label{tab:lean-summary}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrl@{}}
\toprule
\textbf{Module} & \textbf{Lines} & \textbf{Key Verified Identifiers in \code{Statements.lean}} \\
\midrule
\code{SurfaceMoveBounds.lean} & $568$ & \code{RibbonTerminalSprouts.universal\_surface\_move\_bounds}, \\
 & & \code{universal\_surface\_move\_bounds\_sharp} \\
\code{SurfaceLimitGenus.lean} & $2{,}280$ & \code{isolated\_three\_unique}, \\
 & & \code{isolated\_four\_universal\_invariance}, \\
 & & \code{orientable\_limit\_genus\_general}, \\
 & & \code{orientable\_limit\_genus\_isolated}, \\
 & & \code{start\_orientable\_limit\_genus}, \\
 & & \code{nonorientable\_limit\_genus\_general\_tight}, \\
 & & \code{nonorientable\_limit\_genus\_general}, \\
 & & \code{nonorientable\_limit\_genus\_isolated}, \\
 & & \code{start\_nonorientable\_limit\_genus} \\
\code{SurfaceCounterexamples.lean} & $1{,}132$ & \code{HasNimber\_unique}, \\
 & & \code{thm5\_minimal\_isolated\_nimber\_flip}, \\
 & & \code{thm5\_minimal\_isolated\_wl\_flip}, \\
 & & \code{thm5\_minimal\_misere\_wl\_flip}, \\
 & & \code{thm5\_depth3\_reachability\_start3} \\
\midrule
\textbf{Total (Modules 5--7)} & $\mathbf{3{,}980}$ & \textbf{$0$ \code{sorry}s; standard axioms; pure \code{decide} (Thm.~\ref{thm:counterexamples})} \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgements}
The mathematical analysis, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. All $16$ headline declarations in Table~\ref{tab:lean-summary} have been independently machine-checked by the Lean~4 kernel (\code{v4.23.0}, zero \code{sorry}s, standard axioms only), with \code{RibbonTerminalSprouts} formalizing Theorem~\ref{thm:move-bounds}, the abstract \code{SurfaceSproutsModel} formalizing Theorems~\ref{thm:iso4}--\ref{thm:nonorient-genus}, and pure kernel-\code{decide} DAG certificates over \code{orientMoves} verifying the explicit nimber/outcome evaluations and depth-$3$ path of Theorem~\ref{thm:counterexamples}. The surface transition framework and the orientable nimber-flip positions in Parts~(1), (2), and~(4) of Theorem~\ref{thm:counterexamples} are due to Lemoine and Viennot~\cite{LemoineViennot2008} (in particular Figure~15).

\end{document}